\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\BH}{\mathrm{BH}}
\newcommand{\cj}[1]{\overline{#1}}
\newcommand{\h}[1]{\widehat{#1}}
\newcommand{\digits}[1]{\textup{\texttt{#1}}}
\def\zenododoi{10.5281/zenodo.25398659}
\newcommand{\zenodolink}{\ifx\zenododoi\empty\else, \href{https://doi.org/\zenododoi}{doi:\zenododoi}\fi}

\title{Butson Hadamard matrices $\BH(106,6)$ and $\BH(118,6)$}
\author{Austin Schumer}
\address{Black Lab Systems LLC}
\date{December 18, 2026}
\subjclass[2020]{05B20; 15B34}
\keywords{Butson Hadamard matrix, complex Hadamard matrix, cyclotomy, group-developed matrix, bordered construction}

\begin{document}

\begin{abstract}
A Butson Hadamard matrix $\BH(n,6)$ is an $n\times n$ matrix of sixth roots of unity with $HH^*=nI$. Szöllősi conjectured that a $\BH(2p,6)$ exists for every prime $p$, and in the most recent survey of the problem the smallest undecided order of this form is $106$. We construct $\BH(106,6)$ and $\BH(118,6)$. The matrices of order $106$ come from two constructions: two-circulant matrices whose first rows are cyclotomic words twisted by complex conjugation, giving three equivalence classes, and a bordered construction over $C_3\times C_{17}$, giving four more. The matrices of order $118$ come from a four-row border over $C_3\times C_{19}$ and fall into six classes. We prove the four-row border construction in general, give an eight-row border that applies to the orders $2p$ with $p\equiv 13\pmod{18}$, and show that conjugation-twisted words can be used on both sides only when $n$ is a sum of two squares. All matrices are certified in exact arithmetic and listed in compact form.
\end{abstract}

\maketitle

\section{Introduction}

A \emph{Butson Hadamard matrix} $\BH(n,q)$ is an $n\times n$ matrix $H$ whose entries are $q$th roots of unity and which satisfies $HH^*=nI_n$ \cite{butson}. The real Hadamard matrices are the case $q=2$. Matrices over the sixth roots of unity are a natural next case: they contain the real matrices and those over the cube roots of unity, and a $\BH(n,6)$ with no real entries yields a real Hadamard matrix of order $4n$ \cite{ccd}. Their existence is far from settled. Szöllősi conjectured that a $\BH(2p,6)$ exists for every prime $p$ \cite[Conjecture~1.4.47]{szollosi}, and this is Problem~9 of the recent survey of Egan, Kotsireas, London and Ó Catháin \cite{eklo}.

According to that survey, a $\BH(n,6)$ is known at every even order $n<100$, with the orders $86$ and $94$ settled by Nyam-Osor \cite[Appendix~C]{eklo}. Two-circulant matrices with cyclotomic first rows give $\BH(62,6)$, $\BH(82,6)$ and $\BH(146,6)$ \cite{cms}, and an exhaustive search over the same family gives $\BH(122,6)$ and $\BH(202,6)$ \cite{baum}. That search also shows that the family has no member of order $106$ at any index within its reach \cite{baum}. After these results the smallest undecided order of the form $2p$ is $106$ \cite[Appendix~C]{eklo}.

\begin{theorem}\label{thm:main106}
There are at least seven pairwise inequivalent $\BH(106,6)$, even when equivalence allows complex conjugation and transposition. Three are two-circulant (Theorem~\ref{thm:106twisted}) and four are bordered (Theorem~\ref{thm:106bordered}).
\end{theorem}

\begin{theorem}\label{thm:main118}
There are at least six pairwise inequivalent $\BH(118,6)$, even when equivalence allows complex conjugation and transposition (Theorem~\ref{thm:118}).
\end{theorem}

To our knowledge these are the first matrices of these two orders, and the smallest order of the form $2p$ that remains undecided is now $134$.

Three ideas lead to the matrices. The first is a twist of cyclotomy: instead of a word that is constant on cyclotomic classes, we take a word that alternates between a value and its complex conjugate along the classes. The twist keeps the autocorrelation real and keeps the number of unknowns, but it leaves the family that \cite{baum} excludes at order $106$ (Section~\ref{sec:twisted}). The second is a four-row border. A two-block group-developed core whose summed power spectrum is flat except at the two nontrivial characters of a quotient $C_3$ can be completed by four rows and columns (Theorem~\ref{thm:border4}). This is a complex analogue of the border of width four for real Hadamard matrices in \cite[Theorem~5]{eklo}, and it applies to every order $2p$ with $p\equiv 5\pmod 6$. The third is an eight-row border that pairs different characters on the two halves of the border (Theorem~\ref{thm:border8}). It applies to the orders $2p$ with $p\equiv 13\pmod{18}$, including $134$. Finally, Proposition~\ref{prop:obstruction} shows that conjugation-twisted words can be used on both sides only when the order is a sum of two squares. This explains which families succeed at which orders in our searches.

Section~\ref{sec:prelim} fixes notation and the invariants used to separate equivalence classes. Sections~\ref{sec:twisted}, \ref{sec:border4} and \ref{sec:border8} contain the constructions, Section~\ref{sec:obstruction} the obstruction, and Section~\ref{sec:computation} the verification and the searches that found nothing.

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation}
Let $z=e^{\pi i/3}$ and $\omega=z^2$, so that $\mu_6=\{z^e: e\in\Z/6\}$. We record a matrix or word over $\mu_6$ by its exponents, so that a digit $e$ stands for $z^e$. All sums of sixth roots lie in $\Z[z]=\Z[\omega]$, and we compute in the basis $(1,z)$ with $z^2=z-1$. The norm of $a+bz$ is $N(a+bz)=a^2+ab+b^2$, and its values up to $4$ are $0,1,3,4$. Since $2\equiv 2\pmod 3$, the prime $2$ is inert in $\Z[\omega]$, so the elements of norm $4$ are exactly $2u$ with $u\in\mu_6$. The elements of norm $3$ are the elements $u(2z-1)$ with $u\in\mu_6$, and $2z-1=\sqrt{-3}$ is purely imaginary.

\subsection{Two-block matrices}
Let $G$ be a finite abelian group of order $m$, written additively, with character group $\h G$. For $x:G\to\C$ put
\[
\h x(\varphi)=\sum_{g\in G}x(g)\varphi(g),\qquad C_x(t)=\sum_{g\in G}x(g+t)\cj{x(g)},
\]
so that $|\h x(\varphi)|^2=\sum_t C_x(t)\varphi(t)$. The group-developed matrix of $x$ is $X=(x(h-g))_{g,h\in G}$. For $x,y:G\to\mu_6$ we use the two-block matrix
\[
M=\begin{pmatrix} X & Y\\ Y^* & -X^*\end{pmatrix}.
\]
We regard a character $\varphi$ as the vector $(\varphi(g))_{g\in G}$ and write $W_\varphi$ for the span of $(\varphi,0)$ and $(0,\varphi)$ in $\C^{2m}$.

\begin{lemma}\label{lem:blocks}
$X\varphi=\h x(\varphi)\varphi$ and $X^*\varphi=\cj{\h x(\varphi)}\varphi$. The matrix $M$ preserves each $W_\varphi$ and acts on it by
\[
\begin{pmatrix} \h x(\varphi) & \h y(\varphi)\\ \cj{\h y(\varphi)} & -\cj{\h x(\varphi)}\end{pmatrix},
\]
so $MM^*=M^*M=|\h x(\varphi)|^2+|\h y(\varphi)|^2$ on $W_\varphi$. In particular $M$ is a $\BH(2m,6)$ if and only if $C_x(t)+C_y(t)=0$ for all $t\neq0$.
\end{lemma}

\begin{proof}
$(X\varphi)(g)=\sum_h x(h-g)\varphi(h)=\varphi(g)\sum_k x(k)\varphi(k)$, and $(X^*\varphi)(g)=\sum_h\cj{x(g-h)}\varphi(h)=\varphi(g)\,\cj{\h x(\varphi)}$. The action on $W_\varphi$ follows, and for $A=\begin{pmatrix}a&b\\ \cj b&-\cj a\end{pmatrix}$ we have $AA^*=A^*A=(|a|^2+|b|^2)I$. The spaces $W_\varphi$ are mutually orthogonal and span $\C^{2m}$. The last statement follows by Fourier inversion.
\end{proof}

\subsection{Equivalence and invariants}
Two $\BH(n,6)$ are \emph{equivalent} if one is obtained from the other by permuting rows and columns and multiplying rows and columns by sixth roots of unity. We also allow complex conjugation and transposition, so our inequivalence statements are the strongest of the usual ones. For distinct rows $i\neq j$ of $H$, let $\mu_{ij}(e)$ be the number of $k$ with $h_{ik}\cj{h_{jk}}=z^e$. Define
\begin{itemize}
\item $\mathsf M(H)$ as the largest value of $\mu_{ij}(e)$ over all pairs of distinct rows, all pairs of distinct columns and all $e$;
\item $\mathsf J(H)=\sum_\tau R_\tau^2+\sum_\tau C_\tau^2$, where $R_\tau$ is the number of unordered pairs of rows whose sorted vector $(\mu_{ij}(e))_e$ equals $\tau$, and $C_\tau$ is the same count for columns.
\end{itemize}

\begin{lemma}\label{lem:invariants}
$\mathsf M$ and $\mathsf J$ are invariant under equivalence, including complex conjugation and transposition.
\end{lemma}

\begin{proof}
Permutations permute the pairs. Multiplying a row by $z^c$ shifts $e\mapsto e+c$ in the vectors of the pairs containing it, and column multipliers cancel in row quotients; the column statements are symmetric. Conjugation and reversing a pair send $e\mapsto -e$. None of these changes a sorted vector or a maximum. Transposition exchanges the row and column data, and both invariants treat them symmetrically.
\end{proof}

\section{Twisted cyclotomic two-circulants}\label{sec:twisted}

Let $p=53$. The residue $2$ is a primitive root modulo $53$, so every nonzero residue is uniquely $2^{r+13j}$ with $0\le r<13$ and $0\le j<4$. The element $u=2^{13}\equiv 30$ satisfies $u^2\equiv-1$.

\begin{definition}
Let $a_0,\dots,a_{12}\in\Z/6$. The \emph{type~A} word has $x(0)=1$ and $x(2^{r+13j})=z^{a_r}$. The \emph{type~B} word has $x(0)=1$ and $x(2^{r+13j})=z^{(-1)^j a_r}$.
\end{definition}

A type~A word is constant on the cyclotomic classes of index $13$. A type~B word is constant on the classes of index $26$, and its value on $2^{r+13}\langle -1\rangle$ is the conjugate of its value on $2^{r}\langle -1\rangle$.

\begin{lemma}\label{lem:typeAB}
For words of either type, $x(-i)=x(i)$, $C_x$ is real, and $C_x(ut)=C_x(t)$. Hence $C_x$ is determined by the thirteen values $C_x(2^r)$.
\end{lemma}

\begin{proof}
Since $-1=u^2=2^{26}$, negation shifts $j$ by $2$ and preserves $(-1)^j$, so $x$ is even. For any $x$, $C_x(-t)=\cj{C_x(t)}$, and for even $x$ also $C_x(-t)=C_x(t)$, so $C_x$ is real. Substituting $i\mapsto ui$ gives $C_x(ut)=C_x(t)$ for type~A and $C_x(ut)=\cj{C_x(t)}=C_x(t)$ for type~B, because $x(ui)=\cj{x(i)}$ for type~B.
\end{proof}

\begin{remark}
The twist is essentially the only one available. Let $\pi$ be a permutation of $\mu_6$ fixing $1$ that preserves the autocorrelation of every even word with $x(0)=1$. A word equal to a single value $c$ away from $0$ has $C_x(1)=p-2+2\,\mathrm{Re}(c)$, so $\pi$ preserves real parts and can only exchange $z$ with $z^5$ or $z^2$ with $z^4$. A word taking the value $c$ at $\pm1$ and $d$ elsewhere has $C_x(1)=p-4+2\,\mathrm{Re}(c)+2\,\mathrm{Re}(c\cj d)$. With $c=z$ and $d=z^2$ the last term is $1$, and exchanging only one of the two pairs changes it to $-2$. So $\pi$ is the identity or complex conjugation. Applying the identity on the first and third copies of the thirteen classes and conjugation on the second and fourth gives type~B.
\end{remark}

\begin{theorem}\label{thm:106twisted}
For each row of Table~\ref{tab:106words}, let $x$ and $y$ be the words of the stated types with the stated digits, read as $a_0a_1\cdots a_{12}$. Then $M=\begin{pmatrix}X&Y\\Y^*&-X^*\end{pmatrix}$ is a $\BH(106,6)$. The three matrices are pairwise inequivalent.
\end{theorem}

\begin{table}[t]
\centering
\begin{tabular}{@{}cccccccc@{}}
\toprule
case & types & digits of $x$ & digits of $y$ & $|\sum x|^2$ & $|\sum y|^2$ & $\mathsf M$ & $\mathsf J$\\
\midrule
1 & A, B & \digits{3025432313002} & \digits{2105425210335} & 97 & 9 & 27 & 4{,}500{,}018\\
2 & A, B & \digits{3023412331040} & \digits{2143441450553} & 97 & 9 & 30 & 3{,}960{,}690\\
3 & B, B & \digits{3131255101152} & \digits{1331110531535} & 81 & 25 & 36 & 3{,}803{,}386\\
\bottomrule
\end{tabular}
\caption{Words of length $53$ for the two-circulant $\BH(106,6)$ of Theorem~\ref{thm:106twisted}. In case 3 the second digit of $x$ is $1$, so $x(2)=z$ and $x(2^{14})=z^5$.}
\label{tab:106words}
\end{table}

\begin{table}[t]
\centering
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}crrrrrrrrrrrrr@{}}
\toprule
case & $r=0$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12\\
\midrule
1 & $-8$ & 1 & $-4$ & 4 & $-2$ & 4 & 2 & $-1$ & 5 & $-4$ & 7 & $-1$ & 8\\
2 & $-5$ & $-5$ & 2 & 1 & 1 & 7 & $-1$ & $-1$ & $-4$ & 5 & 10 & $-1$ & 2\\
3 & 7 & 3 & 6 & $-3$ & 0 & $-6$ & $-5$ & 8 & $-6$ & 3 & 0 & 0 & 0\\
\bottomrule
\end{tabular}
\caption{The values $C_x(2^r)$ for the words of Table~\ref{tab:106words}. In every case $C_y(2^r)=-C_x(2^r)$.}
\label{tab:106corr}
\end{table}

\begin{proof}
By Lemma~\ref{lem:blocks} it suffices that $C_x(t)+C_y(t)=0$ for $t\ne0$, and by Lemma~\ref{lem:typeAB} it suffices to check $t=2^r$. Table~\ref{tab:106corr} lists $C_x(2^r)$, and direct computation gives $C_y(2^r)=-C_x(2^r)$ in each case. For a hand check, put $h=t/2 \bmod 53$ and let $e(i)$ be the exponent of $x(i)$. Pairing $i$ with $-i-t$ gives
\[
C_x(t)=1+\sum_{j=1}^{26}\beta\big(e(j+h)-e(j-h)\big),\qquad \beta=(2,1,-1,-2,-1,1),
\]
an integer formula. The values $\mathsf M=27,30,36$ separate the three matrices by Lemma~\ref{lem:invariants}.
\end{proof}

\subsection{How the words were found}
Reduction modulo the prime above $3$ sends $z\mapsto-1\in\F_3$, which is a ring homomorphism because $z^2-z+1\mapsto 3$. Both types project to the same $\pm1$ sign words, $2^{13}=8192$ on each side. Exactly $80$ ordered pairs of sign words satisfy the reduced correlation conditions, and joint decimation by $2$ together with exchange of the two sides leaves four representatives. Each sign lifts to the three exponents of its parity, giving $3^{13}$ lifts per side and type. Matching the thirteen correlation values exactly gives no matched signature when both words have type~A, two when the types differ, and one when both have type~B. Each matched signature has two lifts on each side, which are conjugate, and all twelve resulting pairs lie in the three classes of Theorem~\ref{thm:106twisted}. Within this search space Table~\ref{tab:106words} is therefore complete up to equivalence, and the untwisted family has no solution at index $13$, in line with \cite{baum}.

\section{A four-row border}\label{sec:border4}

\begin{theorem}\label{thm:border4}
Let $G$ be an abelian group of order $m$, let $\chi\in\h G$ have order $3$, and put $\chi_1=\chi$, $\chi_2=\cj\chi$. Let $x,y:G\to\mu_6$ satisfy
\[
|\h x(\varphi)|^2+|\h y(\varphi)|^2=
\begin{cases} 2m+4, & \varphi\notin\{\chi_1,\chi_2\},\\ 4, & \varphi\in\{\chi_1,\chi_2\}.\end{cases}
\]
Then a $\BH(2m+4,6)$ exists. Explicitly, let $a_r=\h x(\chi_r)$ and $b_r=\h y(\chi_r)$, choose $\xi_r\in\mu_6$ with $\mathrm{Re}(a_r\cj{\xi_r b_r})=0$, and choose any $\eta_1,\eta_2\in\mu_6$. Let $U$ and $V$ be the $2m\times4$ matrices with columns
\[
u_{r,\sigma}=(\chi_r,\ \sigma\xi_r\chi_r),\qquad v_{r,\sigma}=(\chi_r,\ \sigma\eta_r\cj{\chi_r}),\qquad r\in\{1,2\},\ \sigma\in\{\pm1\},
\]
and put $K^*=-V^*MU/(2m)$. Then
\[
H=\begin{pmatrix}K&U^*\\V&M\end{pmatrix}
\]
is a $\BH(2m+4,6)$.
\end{theorem}

\begin{proof}
The $\xi_r$ exist: $N(a_r)+N(b_r)=4$ with both norms in $\{0,1,3,4\}$, so either one of $a_r,b_r$ vanishes or one is a unit and the other is a unit times $\sqrt{-3}$, and then $a_r\cj{b_r}$ is a unit times $\sqrt{-3}$ and a suitable $\xi_r$ makes $a_r\cj{\xi_rb_r}$ purely imaginary.

Characters are orthogonal of norm $m$, so $U^*U=V^*V=2mI$. Let $P$ be the orthogonal projection onto $W_{\chi_1}\oplus W_{\chi_2}$. The bottom halves of the columns of $V$ run over $\cj{\chi_1}=\chi_2$ and $\cj{\chi_2}=\chi_1$, so $VV^*=2mP$. By Lemma~\ref{lem:blocks}, $MM^*+VV^*=(2m+4)I$, and $MU$ lies in the range of $P$, so $VK^*+MU=(I-P)MU=0$. Further, $KK^*=U^*M^*VV^*MU/(4m^2)=U^*M^*MU/(2m)=4U^*U/(2m)=4I$, since $M^*M=4$ on $W_{\chi_1}\oplus W_{\chi_2}$. Hence $HH^*=(2m+4)I$.

It remains to show that $K$ has sixth-root entries. By Lemma~\ref{lem:blocks},
\[
Mu_{r,\sigma}=\big((a_r+\sigma\xi_rb_r)\chi_r,\ (\cj{b_r}-\sigma\xi_r\cj{a_r})\chi_r\big).
\]
The top of $v_{r',\sigma'}$ meets this vector only if $r'=r$, and the bottom only if $\cj{\chi_{r'}}=\chi_r$, that is $r'\ne r$. So each entry of $V^*MU$ is $m$ times a unit times one of $a_r+\sigma\xi_rb_r$ and $\cj{b_r}-\sigma\xi_r\cj{a_r}$. Both have norm $N(a_r)+N(b_r)\pm2\,\mathrm{Re}(a_r\cj{\xi_rb_r})=4$, so both are twice a sixth root of unity. Therefore every entry of $K$ is a sixth root of unity.
\end{proof}

\begin{corollary}\label{cor:border4}
If $p\equiv 5\pmod 6$ is prime, then $3\mid p-2$, and Theorem~\ref{thm:border4} with $G=C_3\times C_{(p-2)/3}$ applies to the order $n=2p$.
\end{corollary}

The theorem reduces a search for $\BH(2p,6)$ to a pair of sequences on a group of order $p-2$. A useful special form repeats a layer.

\begin{lemma}\label{lem:layers}
Let $G=C_3\times Q$ with $|Q|=q$ and $\chi(j,i)=\omega^j$. Write $x=(A,B,A)$ and $y=(C,C,D)$ for the restrictions of $x$ and $y$ to the three layers, and put $f=2A+B$, $g=B-A$, $f'=2C+D$, $g'=D-C$. Then the hypothesis of Theorem~\ref{thm:border4} holds if and only if, for every character $\psi$ of $Q$,
\[
|\h f(\psi)|^2+|\h{f'}(\psi)|^2=6q+4,\qquad |\h g(\psi)|^2+|\h{g'}(\psi)|^2=\begin{cases}6q+4,&\psi\ne1,\\4,&\psi=1.\end{cases}
\]
\end{lemma}

\begin{proof}
The characters of $G$ are $\chi^r\otimes\psi$. Since $1+\omega^{2r}=-\omega^r$ for $r=1,2$, we get $\h x(\chi^0\otimes\psi)=\h f(\psi)$ and $\h x(\chi^r\otimes\psi)=\omega^r\h g(\psi)$, and similarly $\h y(\chi^0\otimes\psi)=\h{f'}(\psi)$ and $\h y(\chi^r\otimes\psi)=\omega^{2r}\h{g'}(\psi)$. The deficient characters are $\chi^r\otimes1$.
\end{proof}

By Fourier inversion on $Q$, the conditions of Lemma~\ref{lem:layers} are equivalent to
\begin{equation}\label{eq:layercorr}
C_f(t)+C_{f'}(t)=(6q+4)\,\delta_t,\qquad C_g(t)+C_{g'}(t)=(6q+4)\,\delta_t-6\qquad(t\in Q),
\end{equation}
where $\delta_t$ is $1$ for $t=0$ and $0$ otherwise.

\subsection{Order 118}\label{sec:118}
Let $q=19$. A word of length $19$ is given by seven digits $s_0s_1\cdots s_6$: it has exponent $s_0$ at $0$ and exponent $s_{1+(j\bmod 6)}$ at $2^j$, so it is constant on the cosets of $\langle 7\rangle=\{1,7,11\}$ in $(\Z/19)^\times$. In Table~\ref{tab:118words}, take $x=(A,B,A)$ and $y=(C,C,D)$ on $G=C_3\times C_{19}$. We index the core by $(a,j,i)$, where $a\in\{0,1\}$ is the block, $j$ the layer and $i$ the position, and the border by $(r,l)\in\{(1,0),(1,1),(2,0),(2,1)\}$. With a phase pair $(p_1,p_2)$ from Table~\ref{tab:118words} and $t\in\{0,1,2\}$, the exponents of $U$ and $V$ are
\[
U_{(a,j,i),(r,l)}=2rj+a(p_r+3l),\qquad V_{(a,j,i),(r,l)}=2rj(1-2a)+a\big(3l+t\,[r=2]\big).
\]
These are the matrices of Theorem~\ref{thm:border4} with $\xi_r=z^{p_r}$, $\eta_1=1$, $\eta_2=z^t$ and $\sigma=(-1)^l$. For the record, $(\h x(\chi_1),\h x(\chi_2))=(-z,1)$ in both families, while $(\h y(\chi_1),\h y(\chi_2))$ is $(1-2z,-2+z)$ in family I and $(-1-z,-1+2z)$ in family II.

\begin{theorem}\label{thm:118}
For each row of Table~\ref{tab:118corners}, the matrix $H$ of Theorem~\ref{thm:border4} built from the stated family and value of $t$ is a $\BH(118,6)$ with the stated corner $K$. The six matrices are pairwise inequivalent.
\end{theorem}

\begin{proof}
The words are constant on the cosets of $\langle 7\rangle$, so the correlations in \eqref{eq:layercorr} are invariant under $t\mapsto 7t$, and it suffices to check \eqref{eq:layercorr} at $t\in\{0,1,2,4,8,16,13\}$, where it holds. The full identity $HH^*=118I$ is also verified in exact arithmetic (Section~\ref{sec:computation}). The corners follow from $K^*=-V^*MU/114$. The six values of $\mathsf J$ are distinct.
\end{proof}

\begin{table}[t]
\centering
\begin{tabular}{@{}ccccccc@{}}
\toprule
family & $A$ & $B$ & $C$ & $D$ & $(p_1,p_2)$\\
\midrule
I & \digits{0135532} & \digits{1453202} & \digits{0041422} & \digits{2212045} & $(1,2)$\\
II & \digits{0135532} & \digits{1453202} & \digits{0244025} & \digits{4021454} & $(2,0)$\\
\bottomrule
\end{tabular}
\caption{Words of length $19$ for the $\BH(118,6)$ of Theorem~\ref{thm:118}. In family II, $y$ at $(j,i)$ is the conjugate of $y$ of family I at $(1-j,-i)$, so the two families have the same correlations.}
\label{tab:118words}
\end{table}

\begin{table}[t]
\centering
\begin{tabular}{@{}cccccr@{}}
\toprule
case & family & $t$ & rows of $K$ & $\mathsf M$ & $\mathsf J$\\
\midrule
1 & I & 0 & \digits{4425 0014 5244 0322} & 59 & 6{,}411{,}574\\
2 & I & 1 & \digits{4430 0025 5244 0322} & 59 & 6{,}343{,}972\\
3 & I & 2 & \digits{4441 0030 5244 0322} & 59 & 6{,}268{,}618\\
4 & II & 0 & \digits{4414 0003 5222 4144} & 59 & 6{,}434{,}488\\
5 & II & 1 & \digits{4425 0014 5222 4144} & 59 & 6{,}539{,}824\\
6 & II & 2 & \digits{4430 0025 5222 4144} & 59 & 6{,}425{,}026\\
\bottomrule
\end{tabular}
\caption{Corners and invariants of the six $\BH(118,6)$. The first row of case 1 is $4425$ followed by six constant blocks of length $19$ with digits $0,4,2,5,3,1$.}
\label{tab:118corners}
\end{table}

\subsection{Order 106 by a border}\label{sec:106border}
Let $q=17$ and $S=\langle 4\rangle=\{1,4,16,13\}$, so $4^2\equiv-1$. A \emph{twisted} word on $\Z/17$ is given by five digits $d_0d_1d_2d_3d_6$ with $d_0\in\{0,3\}$: it has $w(0)=z^{d_0}=\pm1$, and for $c\in\{1,2,3,6\}$ and $0\le k\le 3$ it has $w(c\cdot4^k)=z^{(-1)^kd_c}$. Such a word is even, and multiplication by $4$ conjugates it, which is the type~B twist of Section~\ref{sec:twisted} in this setting.

\begin{theorem}\label{thm:106bordered}
Let $A=\digits{01325}$ and $B=\digits{04542}$, and let $(C,D)$ be $(\digits{00254},\digits{35121})$ or its conjugate $(\digits{00412},\digits{31545})$, all twisted words on $\Z/17$. With $x=(A,B,A)$ and $y=(C,C,D)$ on $C_3\times C_{17}$, phase pair $(p_1,p_2)=(0,0)$ and $t\in\{0,1\}$, the construction of Theorem~\ref{thm:border4}, in the explicit form of Section~\ref{sec:118} with $q=17$, gives the four $\BH(106,6)$ of Table~\ref{tab:106bordered}. They are pairwise inequivalent and inequivalent to those of Theorem~\ref{thm:106twisted}.
\end{theorem}

\begin{proof}
Exact verification is described in Section~\ref{sec:computation}. All four have $\mathsf M=53$, while the matrices of Theorem~\ref{thm:106twisted} have $\mathsf M\le 36$, and the four values of $\mathsf J$ are distinct.
\end{proof}

\begin{table}[t]
\centering
\begin{tabular}{@{}cccccr@{}}
\toprule
class & $(C,D)$ & $t$ & rows of $K$ & $\mathsf M$ & $\mathsf J$\\
\midrule
1 & $(\digits{00254},\digits{35121})$ & 0 & \digits{4452 4425 1422 4122} & 53 & 4{,}854{,}340\\
2 & $(\digits{00254},\digits{35121})$ & 1 & \digits{4403 4430 1422 4122} & 53 & 4{,}612{,}056\\
3 & $(\digits{00412},\digits{31545})$ & 0 & \digits{4452 4425 1422 4122} & 53 & 4{,}761{,}588\\
4 & $(\digits{00412},\digits{31545})$ & 1 & \digits{4403 4430 1422 4122} & 53 & 4{,}117{,}764\\
\bottomrule
\end{tabular}
\caption{The bordered $\BH(106,6)$ of Theorem~\ref{thm:106bordered}, with $A=\digits{01325}$ and $B=\digits{04542}$ throughout. The value $t=2$ gives the same invariants as $t=1$.}
\label{tab:106bordered}
\end{table}

Figure~\ref{fig:portraits} shows a two-circulant and a bordered matrix side by side.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig/phase_portraits.pdf}
\caption{Phase portraits. Each entry $z^e$ is drawn in the colour of $e$. (a) The two-circulant $\BH(106,6)$ of case 3 of Table~\ref{tab:106words}; the lines separate the blocks $X$, $Y$, $Y^*$ and $-X^*$, and the stripes show the circulant structure. (b) Case 1 of Table~\ref{tab:118corners}; the first four rows and columns are the border, and the core blocks are developed over $C_3\times C_{19}$, which shows as three layers of circulant blocks of size $19$.}
\label{fig:portraits}
\end{figure}

\subsection{The twisted family at other orders}\label{sec:twistedfamily}
Twisted words are defined in the same way on $\Z/q$ for every prime $q\equiv 1\pmod 4$, with $4$ replaced by an element of order four in $(\Z/q)^\times$. Table~\ref{tab:twistedyield} counts the ordered pairs $(x,y)$ in this family that satisfy Lemma~\ref{lem:layers}, found by exhaustive search. At $q=29$ the search splits the seven cosets into two halves and joins the halves on their row sums. The yield grows up to $q=17$ and is zero at $q=29$.

\begin{table}[t]
\centering
\begin{tabular}{@{}rrrrr@{}}
\toprule
$q$ & order $6q+4$ & cosets & words per side & ordered pairs\\
\midrule
5 & 34 & 1 & 72 & 8\\
13 & 82 & 3 & $9.3\cdot10^4$ & 24\\
17 & 106 & 4 & $3.4\cdot10^6$ & 32\\
29 & 178 & 7 & $1.6\cdot10^{11}$ & 0\\
\bottomrule
\end{tabular}
\caption{Exhaustive counts for twisted words in the repeated-layer form of Lemma~\ref{lem:layers}. A side is a pair $(A,B)$ or $(C,D)$ of twisted words with $d_0\in\{0,3\}$, counted up to multiplication by $-1$. At $q=29$ the join on row sums formed $5.8\cdot10^9$ words, $1.8\cdot10^6$ of them passed the spectral filter in canonical form, and none of these completes to a pair.}
\label{tab:twistedyield}
\end{table}

\section{An eight-row border}\label{sec:border8}

The four-row border puts the same character on both halves of each border column, which forces the sums $a_r+\sigma\xi_rb_r$ in the corner. Pairing different characters removes the sums.

\begin{theorem}\label{thm:border8}
Let $G$ be an abelian group of order $m$, and let $\Xi$ be a set of four distinct characters of $G$ with values in $\mu_6$. Let $\alpha,\beta$ be commuting involutions of $\Xi$ such that the group $\langle\alpha,\beta\rangle$ acts regularly on $\Xi$. Let $x,y:G\to\mu_6$ satisfy
\[
|\h x(\psi)|=|\h y(\psi)|=2\quad(\psi\in\Xi),\qquad |\h x(\varphi)|^2+|\h y(\varphi)|^2=2m+8\quad(\varphi\notin\Xi).
\]
Let $U$ and $V$ be the $2m\times 8$ matrices with columns
\[
u_{\psi,\sigma}=(\psi,\ \sigma\,\alpha(\psi)),\qquad v_{\psi,\sigma}=(\psi,\ \sigma\,\beta(\psi)),\qquad \psi\in\Xi,\ \sigma\in\{\pm1\},
\]
and put $K^*=-V^*MU/(2m)$. Then $H=\begin{pmatrix}K&U^*\\V&M\end{pmatrix}$ is a $\BH(2m+8,6)$.
\end{theorem}

\begin{proof}
As in Theorem~\ref{thm:border4}, $U^*U=V^*V=2mI$, and since $\beta$ is a bijection, $VV^*=2mP$ with $P$ the projection onto $\bigoplus_{\psi\in\Xi}W_\psi$. Hence $MM^*+VV^*=(2m+8)I$. The columns of $U$ lie in the range of $P$ because $\alpha(\Xi)=\Xi$, and $M$ preserves each $W_\psi$, so $VK^*+MU=0$. Since $|\h x(\psi)|^2+|\h y(\psi)|^2=8$ on $\Xi$, $M^*M=8$ on the range of $P$, and $KK^*=U^*M^*MU/(2m)=8I$. So $HH^*=(2m+8)I$.

By Lemma~\ref{lem:blocks},
\[
Mu_{\psi,\sigma}=\big(\h x(\psi)\psi+\sigma\h y(\alpha\psi)\,\alpha\psi,\ \ \cj{\h y(\psi)}\,\psi-\sigma\cj{\h x(\alpha\psi)}\,\alpha\psi\big).
\]
The column $v_{\varphi,\tau}$ meets the top of this vector when $\varphi\in\{\psi,\alpha\psi\}$ and the bottom when $\beta\varphi\in\{\psi,\alpha\psi\}$, that is, $\varphi\in\{\beta\psi,\alpha\beta\psi\}$. Because the action is regular, exactly one of $\varphi=\psi$, $\alpha\psi$, $\beta\psi$, $\alpha\beta\psi$ holds. So every entry of $V^*MU$ is $m$ times a unit times one of $\h x(\psi)$, $\h y(\alpha\psi)$, $\cj{\h y(\psi)}$, $\cj{\h x(\alpha\psi)}$. These lie in $\Z[\omega]$ and have norm $4$, so each is twice a sixth root of unity, and every entry of $K$ is a sixth root of unity.
\end{proof}

\begin{corollary}\label{cor:border8}
If $p\equiv 13\pmod{18}$ is prime, then $9\mid p-4$, and Theorem~\ref{thm:border8} with $G=C_3\times C_3\times C_{(p-4)/9}$ applies to the order $n=2p$. The first such orders are $26$, $62$, $134$, $206$ and $278$.
\end{corollary}

\begin{proof}
For $G=C_3\times C_3\times C_r$, the characters trivial on $C_r$ give eight characters of order $3$, and any four of them, labelled as the group $C_2\times C_2$, serve as $\Xi$.
\end{proof}

Together, Corollaries~\ref{cor:border4} and~\ref{cor:border8} apply to every prime $p\ge5$ except those with $p\equiv 1,7\pmod{18}$ (Figure~\ref{fig:coverage}). The orders $122$ and $146$ settled by two-circulant constructions \cite{cms,baum} both lie in the remaining classes.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig/coverage.pdf}
\caption{Primes $p\le 257$ by the border construction that applies to the order $2p$. Filled blue: a $\BH(2p,6)$ was constructed before this paper (every even order below $100$ \cite{eklo}, and $2p=122,146,202$ \cite{cms,baum}). Orange: this paper. White: no construction is cited here. The order $134$ is the smallest of the form $2p$ that remains undecided to our knowledge.}
\label{fig:coverage}
\end{figure}

\begin{table}[t]
\centering
\begin{tabular}{@{}ll@{}}
\toprule
order and group & words $x$ and $y$\\
\midrule
26, \ $C_3\times C_3$ & \digits{002002225}, \ \digits{002002225}\\
62, \ $C_3^3$ & \digits{011325325352214241352241214}\\
 & \digits{011440440404031013404013031}\\
98, \ $C_3^2\times C_5$ & \digits{033333515131515311553315331335355113533133513}\\
 & \digits{033333115535511315153133533513351513315335331}\\
\bottomrule
\end{tabular}
\caption{Examples for Theorem~\ref{thm:border8} with $\Xi$ the characters $(1,0)$, $(2,0)$, $(0,1)$, $(0,2)$ of the $C_3\times C_3$ factor, $\alpha$ the conjugation $(s,t)\mapsto(-s,-t)$ and $\beta$ the exchange $(s,t)\mapsto(t,s)$. Words list $x(u,v,w)$ in lexicographic order of $(u,v,w)$. The resulting matrices have $\mathsf J=25{,}688$, $626{,}482$ and $4{,}993{,}138$.}
\label{tab:border8}
\end{table}

Table~\ref{tab:border8} gives explicit examples at the orders $26$, $62$ and $98$; the order $98=2\cdot49$ is not of the form $2p$, but the theorem does not require it. At these orders a tabu search in the frequency domain finds solutions within seconds, and at order $62$ the words with $x(-g)=x(g)$ alone give $1008$ matching pairs $(x,y)$.

\section{An arithmetic obstruction}\label{sec:obstruction}

\begin{proposition}\label{prop:obstruction}
Let $x:G\to\mu_6$ and let $\sigma$ be an automorphism of $G$ with $x(\sigma g)=\cj{x(g)}$ for all $g$. Then $\sum_g x(g)\in\Z$. Consequently, if $x$ and $y$ both admit such automorphisms and $|\h x(1)|^2+|\h y(1)|^2=n$, then $n$ is a sum of two squares.
\end{proposition}

\begin{proof}
$\sum_g x(g)=\sum_g x(\sigma g)=\cj{\sum_g x(g)}$, so the sum is real, and it lies in $\Z[\omega]\cap\mathbb{R}=\Z$.
\end{proof}

The condition $|\h x(1)|^2+|\h y(1)|^2=n$ holds in Lemma~\ref{lem:blocks} with $n=2m$, in Theorem~\ref{thm:border4}, and in Theorem~\ref{thm:border8} when $1\notin\Xi$.

\begin{corollary}\label{cor:obstruction}
Let $p\equiv 3\pmod 4$ be prime. Then no $\BH(2p,6)$ arises from Lemma~\ref{lem:blocks}, Theorem~\ref{thm:border4}, or Theorem~\ref{thm:border8} with $1\notin\Xi$, using words with a conjugation-twisted symmetry on both sides.
\end{corollary}

\begin{proof}
$2p$ is a sum of two squares only if $p\equiv 1\pmod 4$.
\end{proof}

The corollary matches our data. In case 3 of Table~\ref{tab:106words} both words have type~B, and the row sums are $\pm9$ and $\pm5$ with $81+25=106$. For the twisted words of Theorem~\ref{thm:106bordered} the row sums of $f$ and $f'$ are $-5$ and $9$. At $118$, $62$ and $134$, with $p=59,31,67\equiv3\pmod4$, twisted words cannot appear on both sides: the matrices of Theorem~\ref{thm:118} use plain words, and in our searches at order $62$ only plain families gave solutions. At $98=7^2+7^2$, the families that gave solutions in our searches were twisted.

\section{Computations}\label{sec:computation}

\subsection{Verification}
Every matrix in this paper was checked in exact arithmetic by at least two independent programs. For each pair of rows, the numbers $n_e$ of positions with $h_{ik}\cj{h_{jk}}=z^e$ give the inner product $(n_0-n_2-n_3+n_5)+(n_1+n_2-n_4-n_5)z$, and we check that this is $0$ for $i\ne j$; we check columns in the same way. The accompanying deposit contains the sixteen matrices of Tables~\ref{tab:106words}, \ref{tab:118corners}, \ref{tab:106bordered} and~\ref{tab:border8} as text files, a compact certificate file, and a program using only the Python standard library. The program rebuilds each matrix from the data printed in this paper, computes the corners of the bordered matrices from $K^*=-V^*MU/(2m)$, checks $HH^*=nI$ and $H^*H=nI$ exactly, recomputes $\mathsf M$ and $\mathsf J$, and compares the result with the matrix files. For the matrices of Theorems~\ref{thm:106twisted} and~\ref{thm:118}, the Gram identities were also checked by kernel reduction in Lean~4. The two Lean files are part of the deposit, and the program confirms that their data are the same nine matrices.

\subsection{Searches that found nothing}
Table~\ref{tab:negative} records the exhaustive searches that found no solution.

\begin{table}[t]
\centering
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{8.4cm}>{\raggedright\arraybackslash}p{3.5cm}@{}}
\toprule
order & family & result\\
\midrule
178 & width 4, $q=29$: plain and twisted words at every multiplier index with at most $4$ cosets & no pair\\
178 & width 4, $q=29$: twisted words of order four, $7$ cosets (Table~\ref{tab:twistedyield}) & no pair\\
226 & width 4, $q=37$: plain and twisted words at every multiplier index with at most $4$ cosets & no pair\\
134 & width 8, $C_3^2\times C_7$: words invariant under one or two generators, each a monomial map on $C_3^2$ times a multiplier on $C_7$, with or without the twist; $112$ orbit structures with up to $6\cdot10^{10}$ words per side & no pair in the $107$ runs that completed; $5$ runs exceeded the memory limit\\
\bottomrule
\end{tabular}
\caption{Exhaustive searches with no solution. They cover only the stated families. At order $134$, words with the twist on both sides are excluded in advance by Corollary~\ref{cor:obstruction}.}
\label{tab:negative}
\end{table}

\section{Related constructions and outlook}

\subsection{Related constructions}
Two-circulant matrices with cyclotomic first rows give the orders $62$, $82$ and $146$ \cite{cms}, and an exhaustive version of that search gives $122$ and $202$ \cite{baum}. Twisted cyclotomy enlarges this family without enlarging the search, and the enlarged family contains $\BH(106,6)$. The four-row border is a complex counterpart of the real border of width four in \cite[Theorem~5]{eklo}, and \cite[Theorem~6]{eklo} treats real borders of greater width; the same survey describes the real Hadamard matrices announced in August 2026 as Goethals--Seidel arrays with borders. Classification results for small Butson matrices are in \cite{lampio}.

\subsection{Outlook}
To our knowledge the smallest undecided order of the form $2p$ is now $134$. Theorem~\ref{thm:border8} reduces it to finding a pair of sequences on $C_3\times C_3\times C_7$ with a prescribed power spectrum, and Corollary~\ref{cor:obstruction} rules out twisted words on both sides. At order $134$ the analogues of the families that are most productive at order $62$ have $18$ to $33$ orbits, from about $1.7\cdot10^{13}$ to $10^{24}$ words per side, so a successful search will need a sharper reduction or more computation. The four-row border also applies to the orders $142$, $166$, $178$, $214$ and $226$; at $178$ and $226$ the searches of Table~\ref{tab:negative} found nothing.

\section*{Statement on the use of AI}
The constructions of Section~\ref{sec:twisted}, Theorem~\ref{thm:border4}, Lemma~\ref{lem:layers} and the matrices of Section~\ref{sec:118} were produced via frontier large language models within a proprietary research harness developed by Black Lab Systems LLC. The bordered matrices of Section~\ref{sec:106border}, the searches of Section~\ref{sec:twistedfamily} and Table~\ref{tab:negative}, Theorem~\ref{thm:border8}, Proposition~\ref{prop:obstruction}, the independent verification and the drafting of this manuscript were done with Claude (Anthropic). All statements were checked by exact computation, and the author takes responsibility for the content.

\section*{Data availability}
The certificates, all sixteen matrices and the verification program accompany this preprint in its Zenodo record\zenodolink.

\end{document}